\documentclass[11pt,letterpaper]{article}
\usepackage[letterpaper,margin=1.02in,top=.92in,bottom=.98in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Two-Party Distributed Point Functions with Short Output Shares},pdfauthor={Guy Zyskind}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\F}{\mathbb F}
\newcommand{\Z}{\mathbb Z}
\newcommand{\E}{\mathbb E}
\newcommand{\eps}{\varepsilon}
\newcommand{\ceil}[1]{\left\lceil #1\right\rceil}
\newcommand{\floor}[1]{\left\lfloor #1\right\rfloor}
\newcommand{\pa}[1]{\par\medskip\noindent\textbf{#1.}\enspace}
\newcommand{\hd}{d_{\mathrm H}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\RS}{Ruzsa--Szemer\'edi}
\numberwithin{equation}{section}
\title{\bfseries\fontsize{17}{20}\selectfont Two-Party Distributed Point Functions\\[2pt]with Short Output Shares}
\author{Guy Zyskind\\[-1pt]\normalsize University of Miami\\[-1pt]
\normalsize\href{mailto:guyzyskind@miami.edu}{\texttt{guyzyskind@miami.edu}}}
\date{}
\IfFileExists{lmmi5.pfb}{}{\DeclareMathSizes{10}{10}{7}{6}\DeclareMathSizes{10.95}{10.95}{8}{6}\DeclareMathSizes{9}{9}{7}{6}}
\DeclareMathSizes{17}{14}{10.95}{9}
\begin{document}
\pagenumbering{roman}
\maketitle
\thispagestyle{plain}
\vspace{0.25em}
\begingroup
\renewenvironment{abstract}{\begin{center}\bfseries Abstract\end{center}
  \begin{list}{}{\setlength{\leftmargin}{1.1em}\setlength{\rightmargin}{1.1em}
                 \setlength{\listparindent}{1.3em}\setlength{\parsep}{0pt}}
  \item\relax}{\end{list}}
\begin{abstract}
How short can the keys of a perfectly private two-party distributed
point function be if each party sends only a few bits and the
decoder may be nonlinear? Let $w=\lceil\log_2(N+1)\rceil$ for a
domain of size $N$. For every $r\ge2$ we give a scheme with at most
$r$ bits per output share and $O(w+(w/r)\log_2(2w))$ bits per key.
The decoder tests equality. Correctness is exact, and either key alone
perfectly hides the point and its payload bit. Output shares of
$O(\log\log N)$ bits thus suffice for optimal-order $O(\log N)$ keys.

Three symbols per party suffice for $O(w\log_2(2w))$-bit keys.
If either party sends only one bit, both keys require at least $N$
bits, even with unrestricted output length on the other side.
We obtain the upper bounds by encoding the point so that unequal
inputs give well-separated modular scores.

For every constant output alphabet, the shorter key requires
$\log_2 N+\omega(1)$ bits. We prove this by converting arbitrary
private key distributions into graphs whose edges partition into
$N$ induced matchings of linear size. Logarithmic keys with a fixed
alphabet would give polynomially many such matchings.
\end{abstract}
\endgroup
\clearpage
\section*{Statement on AI Use}
\pdfbookmark[1]{Statement on AI Use}{ai-use}
The author asked OpenAI's Codex to identify open questions in the
literature related to his work on distributed point functions. Codex
identified the question of Boyle, Gilboa, Ishai and Scholl on
non-additive reconstruction. The author directed the investigation
of the connection to induced matchings and asked that the paper
treat the full tradeoff between key length and output length.

Codex developed the distance construction and the reductions,
compared the arguments with prior work and wrote the manuscript.
It also produced Lean proofs of the code construction, the key and
output bounds, privacy, correctness and the binary-output lower
bound. A second Codex agent checked the mathematical arguments.
The appendix describes the formal coverage.
\clearpage
\pagenumbering{arabic}
\section{Introduction}

Can two parties test a hidden point with perfect privacy and
two-bit output shares, using keys close to the length of an address?
Boyle, Gilboa, Ishai and Scholl~\cite[Section~V]{BGIS} ask for the
minimum key length when one allows general reconstruction.
We give an upper bound for every output length from two bits up.
The two-bit case is within a factor $O(\log\log N)$ of the counting
bound. The factor disappears at $O(\log\log N)$ bits per output.

Let $X=[N]$, $N\ge2$, and $I=X\cup\{\bot\}$.
The function indexed by $i\in I$ takes the value $[i=y]$
on a public input $y\in X$, where brackets denote an indicator.
This models a hidden point $\alpha$ with a hidden binary payload
$\beta$ by taking $i=\alpha$ if $\beta=1$ and $i=\bot$ otherwise.
The dealer gives one key to each party. Each party computes an
output share locally from its key and $y$. A public decoder must
recover the function value for every generated key pair. The
distribution of either key alone must be independent of $i$.
All logarithms are to base two. Write $w=\ceil{\log(N+1)}$.

\begin{theorem}\label{thm:main}
For every integer $r\ge2$ there is a perfectly private and
perfectly correct two-party scheme with
\[
      k=O\left(w+\frac{w\log(2w)}r\right)
\]
bits per key and at most $r$ bits per output share. For the
bound $k=O(w\log(2w))$ each party needs just three output
symbols. The decoder tests equality. The dealer uses exactly
$k$ independent fair bits, and each key is uniform on
$\{0,1\}^k$. Public setup, key generation and evaluation take
time polynomial in $w$ with the budget capped at $w$.
\end{theorem}

\begin{theorem}\label{thm:lower}
For every such point-function family with a general public
decoder, perfect correctness and perfect privacy, the following
bounds hold.
\begin{enumerate}
\item Each key has at least $N+1$ possible values.
\item If one party has a binary output alphabet at every input,
each key has at least $2^N$ possible values, irrespective of the
other party's alphabet.
\item If one party has at most $q$ output symbols at every input
for a fixed $q$, even the smaller key support has size $\omega(N)$.
\end{enumerate}
\end{theorem}

Thus three is the minimum common alphabet size for sublinear
keys. The second assertion also explains why allowing an arbitrary
decoder with one-bit output shares cannot improve on sharing the
whole truth table by XOR. The last assertion rules out a constant
number of extra key bits beyond the address length at any fixed
output length. It leaves open whether $O(\log N)$-bit keys suffice
with two-bit outputs.

\pa{How the construction works}
The dealer gives one party a random vector and translates it for
the other party. For each public input the parties compute modular
scores whose difference equals the squared distance between the
encoded target and the encoded input. A code of positive relative
distance keeps nonzero differences far from both ends of a
modular interval. The parties can therefore round their scores
before comparison. A larger output alphabet lets us use more
bits per code symbol, reducing the number of coordinates in each
key. To reach three output symbols, we represent each code symbol
by a unit vector. The squared distance then equals twice the
Hamming distance.

\pa{Why induced matchings appear}
When the keys are uniform and paired by permutations, the pairs
for any given target form a perfect matching. Edges giving the
same first-party reply at that target form an induced matching.
A cross edge of another target would force two different answers
to the same decoder input. Section~\ref{sec:graph} obtains large
induced matchings even for arbitrary key laws and unequal key
lengths. In particular, logarithmic keys with constant output
length would give a graph on $v$ vertices with $v^{\Omega(1)}$
induced matchings, each of size $\Omega(v)$, partitioning its
edges. This is an open problem on \RS{} graphs~\cite{FHS,Csi}.

\subsection{Comparison with prior work}

Gilboa and Ishai~\cite{GI} introduced distributed point functions
(DPFs), and Boyle, Gilboa and Ishai~\cite{BGI} developed function
secret sharing. In an additive DPF, adding the two shares gives
the output in a group. This allows, for example, summation of
shares against a database. Our equality decoder has no such
linearity. The privacy requirement here concerns an individual
key, including everything that can be computed from it.
Section~\ref{sec:reader} also considers a receiver who sees both
output shares at a single input.

The simplest unrestricted construction XOR-shares an encoding
of $i$ into $w$ bits. One party XORs its key with the encoding
of $y$ and the other returns its key. Comparison gives the
answer, with $w$ bits per key and per output share.
For information-theoretic threshold sharing of point functions,
the scheme $\mathrm{TFSS}_3$ of Luo et al.~\cite[Theorem~3]{Luo}
uses two field elements per input bit in a key and one per input
bit in an output share. Li and Zhang~\cite{LZ} study PIR-based
constructions and the information revealed by the output shares.
The total length of keys and output shares can already be
$O(w)$ for two parties. Theorem~\ref{thm:main} attains that order
with $O(\log w)$ bits per share and quantifies the cost of a
further reduction.

For three symbols the geometric idea has a close precedent.
Fischer et al.~\cite[Lemma~18 and preceding construction]{FLN}
translate points in a box by twice a set indicator and color
strips of coordinate sums with three colors. Their matchings use
a subset of the vertices, with a boundary restriction.
A direct cyclic variant already gives the $O(w\log(2w))$ order
for three symbols, as we detail in Section~\ref{sec:antecedent}.
Our construction uses permutations on entire binary key spaces
and a common code construction for the range of output budgets.

\section{The model and the binary-output bound}\label{sec:binary}

Write $A,B$ for the two finite key supports. For each target
$i\in I$ the dealer samples $(a,b)$ from a joint distribution
$\mu_i$ on $A\times B$. Perfect privacy means that all $\mu_i$
have the same left marginal and the same right marginal.
In particular every $a\in A$ and every $b\in B$ has a partner
at every target. The deterministic evaluation maps are $f_y(a)$
and $g_y(b)$. The public decoder $D_y$ may depend on the input
$y$ and has no further secret. Perfect correctness requires
\begin{equation}\label{eq:correct}
    D_y(f_y(a),g_y(b))=[i=y]\quad
    \text{for every }i\in I,\ (a,b)\in\supp\mu_i,\ y\in X.
\end{equation}
Each party holds a single key for all evaluations. Key length
means fixed-length binary representation, so $k$ bits give at
most $2^k$ key values. The lower bounds allow arbitrary joint
laws and unbounded public setup.

\pa{Counting}
A key pair determines the entire function by~\eqref{eq:correct}.
The supports $\supp\mu_i$ are therefore pairwise disjoint.
Fixing one key on the left requires at least $N+1$ different
partners on the right. The symmetric argument applies on the
left. This proves part~1 of Theorem~\ref{thm:lower}.

\pa{One binary alphabet}
Suppose $f_y$ takes values in $\{0,1\}$. Fix $b$ and $y$.
There is a partner of $b$ for $\bot$ and another for $y$.
Thus $u\mapsto D_y(u,g_y(b))$ takes both possible values.
It is a permutation of two symbols, so
\[
       D_y(f_y(a),g_y(b))=f_y(a)\oplus h_y(b),
       \qquad h_y(b)=D_y(0,g_y(b)).
\]
Let $F(a)$ and $H(b)$ be the length-$N$ strings obtained by
evaluating $f_y$ and $h_y$ at all $y$.
At $\bot$ the two strings agree. At each $i\in X$ they differ
exactly by the unit vector $e_i$. Their marginal distributions
are fixed across targets. The common distribution at $\bot$ is
therefore invariant under every translation by $e_i$.
These translations generate the full cube, so the common law is
uniform. Both keys must have at least $2^N$ possible values.
This proves part~2. XOR sharing the truth table attains the bound.

\section{Sharing a distance test}\label{sec:distance}

For a vector $a\in\Z^D$ let $\|a\|^2=\sum_j a_j^2$.
We first give a common sharing procedure for integer codes. We
then construct a single family of codes and choose its alphabet
using the output budget.

\begin{lemma}\label{lem:distance}
Let $P=2^p$, $H\ge1$, $q\ge2$ be integers with $P\le qH$.
Suppose $C:I\to\Z^D$ satisfies
\begin{equation}\label{eq:gap}
    H\le \|C(i)-C(y)\|^2\le P-H\qquad(i\ne y).
\end{equation}
Then there is a scheme with $(D+1)p$ bits per key and $q$
output symbols per party. The keys are individually uniform,
the dealer uses exactly $(D+1)p$ fair bits, and the decoder tests
equality.
\end{lemma}
\begin{proof}
The key space is $(\Z/P\Z)^{D+1}$. For target $i$ put $a=C(i)$.
Choose a uniform vector $R$ and give the two parties
\[
    K_0=R,\qquad K_1=R+(a,\|a\|^2)\pmod P.
\]
The shift is a permutation, which proves privacy and the claimed
randomness cost. At input $y$ write $b=C(y)$. On a key $(x,z)$,
the first party uses score $z-2\langle b,x\rangle$, and the
second uses $z-2\langle b,x\rangle+\|b\|^2$. Take their representatives
$s_0,s_1$ in $[0,P-1]$. For every $R$,
\[
          s_1-s_0\equiv \|a\|^2-2\langle b,a\rangle+\|b\|^2
                  =\|a-b\|^2\pmod P.
\]
Each party sends $\floor{s_j/H}$, which is less than $q$.
A match gives equal scores. Two scores in the same interval
have absolute difference less than $H$, so their difference
modulo $P$ cannot be in $[H,P-H]$. This proves exact correctness
even when the last interval is shorter.
\end{proof}

\subsection{A common family of codes}\label{sec:code}

We need an alphabet of $2^d$ symbols and a word of length
$O(w/d)$ with relative distance at least $2/3$. The outer
Reed--Solomon code~\cite{Reed} reduces the number of messages
that must be handled by an exhaustive search for the inner code.

\begin{lemma}\label{lem:code}
Let $s\ge6$ be least with $w\le s2^{s-4}$.
For every integer $6\le d\le s$ there is a code
\[
      c:I\longrightarrow\{0,\ldots,2^d-1\}^m,\qquad
      m=2^\ell=O(w/d)
\]
with $\hd(c(i),c(j))\ge 2m/3$ for $i\ne j$, where $\hd$ denotes
Hamming distance. Construction of a public description and
encoding take deterministic time polynomial in $w$.
\end{lemma}

\begin{proof}
Put $n=2^s$ and $u=2^{s-4}$. Encode the $w$ bits of an address,
padded to $su$ bits, as the coefficients of a polynomial of degree
less than $u$ over $\F_{2^s}$. Evaluate it at all $n$ elements.
Distinct polynomials agree in at most $u-1$ places by the root
bound. This gives relative distance greater than $15/16$.

Put $Q=2^d$, and take $h=2^z$ to be the least power of two
with $dh\ge3s$. We now encode the $2^s$ field elements as words
of length $4h$ over $Q$ symbols by greedy packing~\cite{Gil}.
For each word $a$ already chosen, forbid words $x$ agreeing with
$a$ at $h$ or more positions. Write $t(a,x)$ for the agreement
count. Then
\[
       \sum_x Q^{t(a,x)}=(2Q-1)^{4h}\le(2Q)^{4h}.
\]
Indeed each position contributes weight $Q$ on the matching
letter and weight one on each of the other $Q-1$ letters.
Moreover,
\[
       2^s(2Q)^{4h}\le Q^{4h}Q^h,
\]
since $s+4h\le dh$ follows from $dh\ge3s$ and $d\ge6$.
With fewer than $2^s$ chosen words, the total weight over all
chosen words and all $x$ is strictly below $Q^{4h}Q^h$.
Some candidate therefore has weight less than $Q^h$ against
every chosen word. Select the first such candidate in
lexicographic order. The relative distance exceeds $3/4$.

Concatenate the two codes. The resulting length $m=4h\,2^s$
is a power of two, and the relative distance exceeds
$(15/16)(3/4)=45/64>2/3$.
Minimality gives $s2^s=O(w)$, including the case $s=6$, and
$dh<6s$. Thus $md=O(w)$.
The inner search examines at most $2^{4dh}<2^{24s}$ words per
step. Since $s\le\ceil{\log w}+6$, this is polynomial in $w$.
A field representation can be found by enumerating monic binary
polynomials of degree $s$ and testing divisibility by monic nonconstant
polynomials of degrees at most $\floor{s/2}$. Use the resulting
power basis for the messages and enumerate field elements in
binary order. All public choices can therefore be made uniformly.
\end{proof}

\subsection{Choosing the output alphabet}

\pa{Three symbols}
Take $d=6$ in Lemma~\ref{lem:code}. For each symbol replace its
value by the corresponding unit vector of dimension $64$.
The new code $C$ has dimension $64m$ and
\[
       \|C(i)-C(y)\|^2=2\hd(c(i),c(y)).
\]
For distinct addresses this lies in $[4m/3,2m]$. In
Lemma~\ref{lem:distance} put $P=4m$ and $H=\ceil{4m/3}$.
Then $P\le3H$ and $2m\le P-H$. The key length is
\[
       (64m+1)(\ell+2)=O(w\log(2w)).
\]
The dealer uses a fixed binary tape even though the parties send
trits. This gives the required bound for $2\le r\le12$.

\pa{Larger alphabets}
For $r\ge13$, use
\[
       d=\min\{s,\floor{(r-1)/2}\},\qquad Q=2^d.
\]
Use the code symbols themselves as integer coordinates, so $D=m$.
Set $P=mQ^2$ and $H=m/2$. Distinct words satisfy
\[
   H\le \hd(c(i),c(y))
       \le\|c(i)-c(y)\|^2\le m(Q-1)^2\le P-H .
\]
The number of output labels is $2Q^2=2^{1+2d}\le2^r$.
The key length is
\[
       (m+1)(\ell+2d)
           =O\left(w+\frac{w\log(2w)}d\right).
\]
If $d=s$, then $\ell=s+z+2=O(s)$ by the choice of $h$,
so the key length is $O(w)$. Otherwise $d=\Theta(r)$.
For budgets above $w$ one can also use the simple XOR sharing of
the address. This proves Theorem~\ref{thm:main}.

\pa{Communication and work}
The dealer sends $k$ bits on each of its two links.
If the public input must be transmitted, it takes at most $w$
bits per party. Each party returns at most $r$ bits, with two bits
sufficient to encode a trit. After encoding, generation and
evaluation take $O(D)$ arithmetic operations on $O(\log(2w))$-bit
words. There is no database preprocessing. The exhaustive search
in Lemma~\ref{lem:code} is only used for public setup.

\subsection{Relation to the three-color construction}\label{sec:antecedent}

The fixed-alphabet estimate can also be seen directly in the
geometry of Fischer et al.~\cite{FLN}. We give the cyclic version
to separate the earlier idea from the dependence on $r$.

Take sets $T_i$ of size $p=O(w)$ in a universe of size $O(w)$,
with $|T_i\cap T_y|\le p/2$ for distinct indices. Such a family is
obtained from Lemma~\ref{lem:code} at $d=6$ by taking the sets of
position-symbol pairs. Use keys $R$ and $R+2\mathbf 1_{T_i}$ for
a uniform vector modulo $3p$. The parties sum their respective
keys on $T_y$ and the second subtracts $2p$. At a match the sums
agree. Otherwise their difference modulo $3p$ lies in $[p,2p]$.
Three consecutive intervals of length $p$ therefore suffice.

Here the translation is a permutation because it wraps around
the box. Sampling a uniform residue modulo $3p$ generally requires
a variable number of fair bits. The unit-vector construction above
uses a power-of-two modulus and extends to the larger-alphabet
tradeoff through the same distance identity.

\subsection{Privacy of a pair of output shares}\label{sec:reader}

A separate receiver may see both shares at a single input and
possess neither key. A standard relabeling makes this pair reveal
only the function value. This addresses the distinction between
key privacy and function-private outputs considered
in~\cite{BGI,LZ}.

In our constructions the number $q$ of labels is either three or
a power of two. Identify them with $\F_q$. Include the same
independent pair $(a,b)$, uniform in $\F_q^\times\times\F_q$,
in both keys. Replace each outgoing label $u$ by $au+b$.
Equal labels give a uniform diagonal pair. Distinct labels give
a uniform ordered pair of different symbols since there is a
unique invertible affine map taking any such pair to another.
This adds $O(\log q)$ bits per key and preserves individual key
privacy. Sampling $a$ exactly can use rejection sampling.
This extra guarantee concerns one input. Reusing the same
relabeling across inputs can reveal relations among the replies.

\section{Induced matchings from private keys}\label{sec:graph}

A matching is induced if its endpoints span just the matching
edges. An $(s,t)$-\RS{} graph has its edge set partitioned
into $t$ induced matchings of size $s$. We will use the
\RS{} theorem~\cite{RS,FHS}, which implies that $t=o(v)$
in any family of such graphs on $v$ vertices with $s=\Omega(v)$.

\begin{theorem}\label{thm:rs}
Suppose that $M=\min\{|A|,|B|\}$ and that at every input at
least one party has at most $q$ possible output symbols.
For each fixed $0<\eta<1$ there is a simple bipartite
$(s,N)$-\RS{} graph on $v=O_\eta(M)$ vertices with
\[
                 s\ge\frac{(1-\eta)v}{2q}.
\]
The party with the smaller support may have the larger alphabet.
\end{theorem}

For fixed $q$, the theorem gives $N=o(v)$ and hence $N=o(M)$,
proving part~3 of Theorem~\ref{thm:lower}. For a shorter key of
$k$ bits one has $M\le2^k$, so $k\ge\log N+\omega(1)$.

\subsection{The matching condition}

\pa{Reducing to equality}
Suppose first that the left party has at most $q$ replies
at every input. A simple conversion illustrates the relevant
property of the supports. Sample $b$ from the common right law.
For every $i\in I$, draw $a_i$ from the conditional law of the left
key at $i$ given $b$, independently conditional on $b$. Then
\begin{equation}\label{eq:equality}
     f_y(a_i)=f_y(a_y)\quad\Longleftrightarrow\quad i=y.
\end{equation}
Indeed equality would give the original decoder identical inputs
on $(a_i,b)$ and $(a_y,b)$, so~\eqref{eq:correct} forces $i=y$.
The reverse implication is immediate. Thus one can give the
right party the whole tuple $(a_j)_{j\in I}$ and the left party
$a_i$ at target $i$. Their marginal laws are fixed. At $y$ the
parties send $f_y(a_i)$ and $f_y(a_y)$ and compare for equality.
This conversion can enlarge the right key. The graph proof
works with the original supports and allows the short side
to depend on $y$.

\pa{Induced cells}
Suppose some bipartite graph has its edges partitioned into
matchings indexed by $i\in I$ or a subset of $I$. Each vertex
is labeled by a key name on its side, and each edge of matching
$i$ has labels in $\supp\mu_i$. Different vertices may carry
the same name. For a real target $y$ partition its matching by
the left reply $f_y(a)$ if this side has at most $q$ replies,
and by $g_y(b)$ otherwise. Each class is induced in the whole
graph. Indeed, consider edges $(u,v)$ and $(u',v')$ of the
class. If the partition uses the left reply, an edge $(u,v')$
would give the decoder the same pair of replies at $y$ as
$(u',v')$. It must therefore belong to matching $y$. The
matching property forces $v=v'$. For the right reply compare
instead to $(u,v)$.

In particular, suppose $|A|=|B|=M$ and the dealer gives out
$a,\pi_i(a)$ for uniform $a$ and bijections $\pi_i:A\to B$.
These bijections are edge-disjoint by correctness. For each
real target the largest class gives an induced matching of
size at least $M/q$ in the graph on $2M$ vertices. Retain
these classes, trimmed to a common size.

\begin{proposition}\label{prop:converse}
For fixed bijections $\pi_i$ with pairwise disjoint graphs,
a scheme of this form with at most $q$ output symbols on each
side exists if and only if every real matching splits into at
most $q$ induced matchings in the union including the dummy.
\end{proposition}
\begin{proof}
Necessity follows from the class argument. For sufficiency,
write $c_y(a)$ for the class of $(a,\pi_y(a))$. The parties
send $c_y(a)$ and $c_y(\pi_y^{-1}(b))$. At a match these
are equal. If they agree on $(a,b)$, then $(a,b)$ joins the
endpoints of edges of one induced class. It must itself be the
edge of that class at $a$, so $b=\pi_y(a)$. Edge-disjointness
forces the target to be $y$. Uniformity of both keys follows
from bijectivity.
\end{proof}

\subsection{Arbitrary joint laws}

\begin{proof}[Proof of Theorem~\ref{thm:rs}]
Order the parties so that $|A|=M$ and let $\mu$ be the common
left marginal. We will sample right vertices and reserve enough
copies of each left name to match most of them simultaneously
for every target. Put
\[
     \eps=\eta/2,\qquad L=\ceil{4M/\eps^2},\qquad
     c_a=\ceil{L\mu(a)} .
\]
Make $c_a$ left vertices carrying name $a$, for at most $L+M$
vertices on that side. Independently sample $L$ right names
$b_j$ from their common law, one for each of $L$ right vertices.
For every $i\in X$ and $j\in[L]$, sample $a_{ij}$ from the
conditional left law at $i$ given $b_j$, independently conditional
on the right names. For fixed $i$ the $a_{ij}$ are independent
with law $\mu$.

Let $X_{ia}$ count occurrences of $a$ among those $L$ samples.
Discard excess pairs separately for each matching. The number
of deletions at $i$ is
\[
             Z_i=\sum_a (X_{ia}-c_a)_+ .
\]
Since the deviations from the means sum to zero,
\[
 \E Z_i\le \tfrac12\sum_a \E|X_{ia}-L\mu(a)|
       \le\tfrac12\sum_a\sqrt{L\mu(a)}
       \le\tfrac12\sqrt{ML}\le\eps L/4.
\]
Here the second inequality uses the binomial variance and the
third uses Cauchy--Schwarz.

Changing one sampled left name changes $Z_i$ by at most one.
Expose these $L$ names in order. At any step the conditional
expectations of $Z_i$ for two different next names differ by at
most one, by coupling all remaining draws identically.
The increments of the sequence of conditional expectations thus
have absolute value at most one and conditional mean zero.
Distinct increments are orthogonal by conditioning on the earlier
history. Consequently $\operatorname{Var}Z_i\le L$ and
\[
           \Pr[Z_i>\eps L]\le\frac{16}{9\eps^2 L}
                         \le\frac4{9M}.
\]
Since $N<M$, a union bound gives an outcome with at most
$\eps L$ deletions at every real target.

For each target match the retained right vertices injectively
to the copies of their sampled left names. This is possible by
the capacities $c_a$. Copies may be reused across different
matchings. No edge is repeated across targets because the same
pair of names cannot support two distinct functions.
Take a largest induced class in each matching, truncate these
classes to the smallest chosen size and discard all other
edges. For $v\le2L+M$ the common size is at least
\[
             \frac{(1-\eps)L}{q}\ge\frac{(1-2\eps)v}{2q}
\]
by $M/L\le\eps^2/4$. This proves the theorem.
\end{proof}

The construction of Fischer et al.~\cite{FLN} gives
$v^{\Omega(1/\log\log v)}$ induced matchings of linear size.
See also~\cite{FHS,Csi}. At constant output size our key bound
recovers this scale. If $k=o(\log N\log\log N)$ for the smaller
key, then the graphs above satisfy
$\log N=\omega(\log v/\log\log v)$, since $v\ge N$ and
$\log v\le k+O(1)$. At $k=O(\log N)$ the number of matchings
would be polynomial in $v$. The logarithmic-key case of
Theorem~\ref{thm:main} allows $q$ to grow, so it does not
give this conclusion with linear-sized matchings.

\section{Conclusion and Open Questions}

Three output symbols suffice to reduce the key length from
linear in the domain size to within a factor $O(\log\log N)$ of
the address length. With $O(\log\log N)$-bit output shares,
the key length is optimal up to a constant factor.

Can a fixed output alphabet, even four symbols, give
$O(\log N)$-bit keys? Theorem~\ref{thm:rs} gives a necessary
graph construction. Proposition~\ref{prop:converse} gives a
sufficient one with the additional structure of perfect
matchings. Can the gap between these conditions be narrowed?
More generally, how slowly can the output length grow while
retaining logarithmic keys?

\appendix
\section{Formal verification}\label{sec:lean}

The Lean 4 proofs use Mathlib. The names below are
in the namespace \texttt{Point} unless otherwise indicated.

\pa{Existence, privacy and correctness}
For $N\ge2$, $r\ge2$ and $w=\ceil{\log(N+1)}$,
\texttt{tradeoff} proves the existence of a key length $k$ with
\[
       kr\le 10{,}800{,}000\, w\,(r+1+\ceil{\log w})
\]
and a scheme \texttt{HasDPF} on \texttt{Option (Fin N)} with
$2^r$ available output symbols. The constant is a loose common
bound on both parameter cases. For any finite target type
of size at most $2^w$ and $w\ge2$, \texttt{tritBound} proves
$k\le900{,}000\,w(1+\ceil{\log w})$ with three output symbols.
The formal model takes a uniform tape in $\{0,\ldots,2^k-1\}$
as the first key and a target-dependent permutation of this
tape as the second. It requires correct equality decoding on
all inputs including the dummy. The theorem \texttt{hideBit}
specializes to the hidden payload on real inputs.
The theorem \texttt{identicalLaw} proves equality of sums
against every natural-valued test for a permutation and the
identity. Uniform finite sampling gives the privacy statement.

\pa{Construction}
\texttt{Code.greedy} proves the weighted counting and extension
argument for $d\ge6$ and $3s\le dh$. The proof of \texttt{Code.outer}
uses Mathlib's \texttt{Polynomial.injective\_ofFn},
\texttt{Polynomial.ofFn\_natDegree\_lt} and
\texttt{Polynomial.card\_le\_degree\_of\_subset\_roots}.
With \texttt{GaloisField.card} and \texttt{Code.concatenate},
\texttt{Code.code} proves the distance bound. Theorems
\texttt{outerChoice}, \texttt{innerChoice}, \texttt{lengthBound}
and \texttt{codeAt} supply the finite parameters.
\texttt{Square.construct} proves Lemma~\ref{lem:distance}
for nonnegative coordinates, which suffice here.
\texttt{oneHotDist}, \texttt{trits} and \texttt{multi} specialize
it to both alphabets. The Lean proof uses existence of finite
embeddings and codes. Deterministic enumeration, representation
of the field and running times are justified in the text.
For the optional relabeling over a field, \texttt{Reader.preserves}
checks equality decoding for a nonzero slope.
\texttt{Reader.equalFibres} and \texttt{Reader.diffFibre}
give the fiber counts by a bijection and unique existence.

\pa{Lower bounds and graphs}
\texttt{Lower.counting} and \texttt{Lower.binaryLower} prove
parts~1 and~2 of Theorem~\ref{thm:lower}. The hypothesis
\texttt{Lower.Law} gives nonnegative real masses with equal
marginals across targets and positive mass for each key in its
marginal support. Normalization is unnecessary.
\texttt{Lower.OK} requires~\eqref{eq:correct}. The binary
theorem proves the two support bounds via surjectivity.
\texttt{Lower.tupleEq} checks~\eqref{eq:equality} for a tuple
of supported pairs. \texttt{Lower.inducedLeft} and
\texttt{Lower.inducedRight} exclude cross edges from local
correctness and matching uniqueness.
\texttt{Lower.perfectDecoder} proves the converse decoding
identity given edge-disjoint bijections and induced classes.
The sampling and concentration argument and the use of the
\RS{} theorem are mathematical proofs in the text.
\end{document}